\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[margin=2.6cm]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\Cf}{C(f)}
\newcommand{\Sc}{\mathcal S_f}
\newcommand{\Bb}{\overline B_2}
\newcommand{\e}{\mathrm e}

\title{The constant term in the Ces\`aro mean of pair singular series\\ of quadratic polynomials}
\author{Valerio Piattelli \and Jasper Reichardt}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
For an irreducible quadratic polynomial $f$ with integer coefficients and no fixed prime divisor, the
pair singular series $S_f(h)$ is the local weight that the Hardy--Littlewood heuristic attaches to the
pair $f(t),f(t+h)$. Its mean value is $\Cf^2$, and the Ces\`aro sum of the deviation is expected to behave like
$-\tfrac12\Cf\log H$ (this is proved for monic $f$ in the preprint [Re3]), the analogue for polynomial values of a term
known for the twin-prime singular series. This note is about the next term, a constant:
\[
\sum_{1\le h<H}\Bigl(1-\frac hH\Bigr)\bigl(S_f(h)-\Cf^2\bigr)=-\tfrac12\,\Cf\log H+A_f+o(1),
\]
for discriminants of either sign. A proof, due to the first author, is proposed in the manuscript~[P]. It has been
formalised in Lean conditionally on four premises that restate restricted forms of published estimates;
neither the manuscript nor the correspondence between the formal and the printed statements has yet been
read by a specialist. Here we write the
constant $A_f$ in a closed form in which the regular split primes do not appear, and compare it with a direct
computation for five polynomials. We also explain the step of [P] that treats the range left open in the second author's preprints~[Re3,~Re5]. In that range the problem sits at the square-root barrier in two dual
formulations at once. At that barrier [P] obtains a saving of a power of $\log H$, because one of the two moduli is a product of two independent variables and so almost always has a divisor of suitable size. Everything here concerns averages of singular series.
\end{abstract}

\section{Introduction}

Let $f(t)=at^2+bt+c\in\Z[t]$ be irreducible, with discriminant $\Delta=b^2-4ac$ (not a square), and
admissible: for every prime $p$ the number $\omega(p)$ of roots of $f$ modulo $p$ is less than $p$. For
$h\in\Z$ let $\nu_p(h)$ be the number of $t\bmod p$ with $f(t)\equiv f(t+h)\equiv0\pmod p$. Put
\[
\Cf=\prod_p\frac{1-\omega(p)/p}{1-1/p},\qquad
S_f(h)=\prod_p\frac{1-(2\omega(p)-\nu_p(h))/p}{(1-1/p)^2}\qquad(h\ne0),
\]
both products taken over primes in increasing order. The product for $\Cf$ converges
(conditionally) to a positive number. For $h\ne0$ the quotient $S_f(h)/\Cf^2$ is the
absolutely convergent product of the nonnegative local factors
$p(p-2\omega(p)+\nu_p(h))/(p-\omega(p))^2$; it vanishes exactly when one of them does, which can
happen only at $p\in\{2,3\}$. In particular $S_f(h)$ is the limit of its ordered partial
products. In the conjectures of Hardy and Littlewood [HL] and of Bateman and Horn [BH], $\Cf$ is the constant in the conjectured asymptotic for the number of prime values $f(t)$, and $S_f(h)$ is the corresponding constant for the pairs $f(t)$, $f(t+h)$. The arithmetic function $S_f$ is unconditionally defined and
explicitly computable. Every statement below is about $S_f$ alone.

The mean value of $S_f$ is $\Cf^2$. This is a case of a theorem of Kowalski [Ko, Proposition~5.2] on
singular series of a polynomial family averaged over its shifts (there as a limit over pairs of shifts,
which by translation invariance is a triangular average over $h$, and for the nonnegative $S_f$ this gives the plain mean as well; no rate is given); see also [Re1]. For $f(t)=t$ and all offsets varying it is Gallagher's theorem [Ga]. Averages over a family of polynomials, as in the work of Baier and Zhao on $n^2+k$ [BZ1, BZ2], are a different question. The
question is the second-order term. For $f(t)=t$, where $S_f$ is the twin-prime singular series, the
answer is classical. Friedlander and Goldston [FG] proved
$\sum_{h\le H}S_f(h)=H-\tfrac12\log H+O((\log H)^{2/3})$, and in Ces\`aro form
\[
\sum_{h\le H}(H-h)\,S_f(h)=\tfrac12H^2-\tfrac12H\log H+\tfrac12(1-\gamma-\log2\pi)H+O(H^{1/2+\varepsilon})
\]
by [FG] and Montgomery and Soundararajan [MS1]; this is \eqref{eq:conj} below for $f(t)=t$, with $A_f=\tfrac12(2-\gamma-\log2\pi)$. Vaughan [Va]
sharpened the error term of the Ces\`aro form, Goldston and Suriajaya showed that it is
$\Omega_\pm(H^{1/4})$ [GSu1], and for smoother (Riesz) weights they gave an explicit formula in terms of the
zeros of the Riemann zeta function [GSu2]. Montgomery and
Soundararajan~[MS] showed that the negative term $-\tfrac12\log H$ governs the variance of primes in short intervals
(conditionally on a uniform Hardy--Littlewood conjecture). For a general polynomial the second author
proposed [Re1, Conjecture~1] that
\begin{equation}\label{eq:conj}
\sum_{1\le h<H}\Bigl(1-\frac hH\Bigr)\bigl(S_f(h)-\Cf^2\bigr)=-\tfrac12\,\Cf\log H+A_f+o(1)\qquad(H\to\infty)
\end{equation}
with a constant $A_f$. Note the \emph{first} power of $\Cf$ in the logarithmic term. A term of the same
shape occurs for prime elements of a number field $K$: Kuperberg, Rodgers and Roditty-Gershon
[KRR, Theorem~4] obtain $-w(0)R_K\log(H^n)$ for a different singular series (pairs $\alpha,\alpha+\eta$ of
prime elements, an $n$-dimensional sum) normalised to mean $1$, where $R_K$ is the residue of $\zeta_K$
and $1/R_K$ plays the role of $\Cf$ (compare $W_f(H)\sim-\log H/(2\Cf)$ in the normalisation
of [P] used below); they leave the constant term open. Outside the second author's preprints discussed below, we know of no earlier determination of
the second-order term for a fixed irreducible quadratic $f$ (a heuristic variance law for primes $n^2+1$ with a numerically fitted
constant is in [Ri, \S6.2]); we have not searched MathSciNet or zbMATH. For the reducible
polynomial $t(t+2)$, that is, for the singular series of two twin-prime pairs at distance
$6i$, an expansion through the constant term has recently been proposed by Merdy [Me]
(unrefereed); there the leading term is of order $(\log H)^2$, and the transition range is
treated with [DM, Lemma~8], one step of $q$-van der Corput differencing
and the Weil bound. [P, \S6] uses the same two steps for its rows, but proves the one-step
bound it needs directly, because [DM, Lemma~8] does not fit the phase of a row (see \S3.3). The conjecture is
about the Ces\`aro mean on purpose. For quadratic $f$ the sharp sum
$\sum_{h\le H}(S_f(h)-\Cf^2)$ has jumps that grow like $\log\log H$, because $S_f(h)$ is unbounded, so it
admits no expansion of this kind [Re1, Remark after Conjecture~1].

For monic quadratics the logarithmic term of \eqref{eq:conj} is proved in the preprint [Re3, Theorem~21 (``E'')], and
the constant $A_f$ is obtained there under a hypothesis on weighted Weyl sums. In terms of an auxiliary
dilation parameter $u$, power savings were later obtained for $u>H^{0.47}$ [Re3; Re5, Theorem~5] and, for
negative discriminants, for $u\le H^{1/3-c}$ [Re5, Theorem~8]. The range in between, and for positive
discriminants the whole range $u\le H^{0.47}$, remained open. The manuscript [P], whose proof is due to the first author, gives an
argument for the constant in general; its status is described in the final section. The results this note
rests on, [P] and [Re1--Re5], are unrefereed manuscripts of the two authors.

\begin{theorem}[Piattelli {[P, Theorem~2]}; not yet refereed]\label{thm:main}
Let $f\in\Z[t]$ be an admissible irreducible quadratic polynomial. Then for every $A>0$ and all integers
$H\ge16$,
\[
\sum_{1\le h<H}\Bigl(1-\frac hH\Bigr)\bigl(S_f(h)-\Cf^2\bigr)
=-\tfrac12\,\Cf\log H+A_f+O_{f,A}\bigl((\log\log H)^{-A}\bigr),
\]
where $A_f=\Cf^2\,C^\star_f$ and $C^\star_f$ is the constant (11.1) of [P]; Proposition~\ref{prop:constant}
gives a closed form for it.
\end{theorem}

The implied constant is not explicit: the proof works for $H\ge H_0(f,A)$, and the range $16\le H<H_0$ is
absorbed into it. ``For every $A$'' restates the form $(\log\log H)^{-2\varepsilon_0}$ with a free
parameter $\varepsilon_0>0$ in which [P] obtains the remainder (Section~\ref{sec:proof}). Note the numbering: Theorem~\ref{thm:main} is
Theorem~2 of [P]; Theorem~1 of [P] concerns fixed moduli and is cited as such below.

In particular, granted [P], Conjecture~1 of [Re1] holds in Ces\`aro form, along integers $H$, for every admissible
irreducible quadratic in $\Z[t]$, monic or not, with $\Delta$ of either sign.

\begin{remark}[Scope]\label{rem:scope}
(i) [Re1] states the conjecture for integer-valued $f$. Polynomials such as $(t^2+t)/2+c$ are not in
$\Z[t]$ and are not covered here. (ii) The remainder is weak, and the argument of [P] is purely
asymptotic: already for illustrative parameter choices one of its constraints forces $\log H$ to be
at least about $10^{30}$ [P,~\S1.3]; no global threshold has been computed. The constant $A_f$, by contrast, is accessible:
Proposition~\ref{prop:constant} gives it in closed form, in terms of $L(1,\chi)$,
$L'(1,\chi)$, finitely many local terms, an absolutely convergent sum over inert primes and
finitely many absolutely convergent integrals, and Section~\ref{sec:constant} computes it.
\end{remark}

\paragraph{Notation.} In [P] the theorem is stated for the normalised series $S_f(h)/\Cf^2$, with
$W_f(H)=\sum_{1\le h<H}(1-h/H)(S_f(h)/\Cf^2-1)$; the statement reads
$W_f(H)=-\log H/(2\Cf)+C^\star_f+O((\log\log H)^{-A})$, and \eqref{eq:conj} is $\Cf^2W_f(H)$. We write
$\e(x)=e^{2\pi ix}$, $\e_q(x)=\e(x/q)$, and $\Bb(x)=\{x\}^2-\{x\}+\tfrac16$.

\section{The constant}\label{sec:constant}

Fix a finite set $\Sc$ of primes containing $2$, $3$ and the primes dividing $a\Delta$; call the primes of $\Sc$ \emph{special} and the other primes \emph{regular}. Let $D_0$ be the discriminant of $\Q(\sqrt\Delta)$ and $\chi=\bigl(\frac{D_0}{\cdot}\bigr)$
its Kronecker symbol. A regular prime $p$ is split if $\chi(p)=1$ (then $\omega(p)=2$) and inert if
$\chi(p)=-1$ (then $\omega(p)=0$). Put
\[
P(s)=\prod_{p\in\Sc}\frac{p\,(p-2\omega(p)+\nu_p(s))}{(p-\omega(p))^2},\qquad P_f(0)=\prod_{p\in\Sc}\frac p{p-\omega(p)},
\]
so that $P$ is periodic modulo any $Q_f$ supported on $\Sc$ and divisible by every prime of $\Sc$ and by $|D_0|$.
For a reduced residue $r\bmod Q_f$ let
\[
\Psi_r(u)=\frac{Q_f}2\sum_{s\bmod Q_f}P(s)\Bigl[\Bb\Bigl(\frac{\bar rs}{Q_f}\Bigr)-\Bb\Bigl(\frac{\bar rs+u}{Q_f}\Bigr)\Bigr],
\]
and
\[
I_f=\sum_{r\in(\Z/Q_f\Z)^\times}\frac{1+\chi(r)}{\varphi(Q_f)}\int_1^\infty\Psi_r(u)\,\frac{du}{u^2}.
\]

\begin{proposition}\label{prop:constant}
The constant of Theorem~\ref{thm:main} is
\[
C^\star_f=\frac12+\frac{I_f-\frac12}{P_f(0)\,\Cf}
-\frac1{2\Cf}\Bigl[\gamma+\frac{L'}{L}(1,\chi)
+\sum_{p\in\Sc}\Bigl(\frac{\log p}{p-1}+\frac{\chi(p)\log p}{p-\chi(p)}\Bigr)
+\sum_{\substack{p\ \mathrm{regular}\\ \chi(p)=-1}}\frac{2\log p}{p^2-1}\Bigr],
\]
where $\gamma$ is Euler's constant. No regular split prime occurs in it. Granted
Theorem~\ref{thm:main}, its value does not depend on the choice of $\Sc$ and $Q_f$.
\end{proposition}

\begin{proof}
By [P, (11.1)], $C^\star_f=C_{\mathrm{diag}}+C_{R_0}+\sum_{k>1}C_{\mathrm{off}}(k)$. The three terms
come from the decomposition of Section~\ref{sec:proof}: the endpoint part and the oscillatory part of
the moduli with $k=1$, and the fixed moduli $k>1$.

\emph{The fixed moduli.} By [P, Theorem~1(2)], $C_{\mathrm{off}}(k)$ vanishes unless $k=p$ is a regular split
prime, and $C_{\mathrm{off}}(p)=-\log p/(\Cf(p-1)(p-2))$.

\emph{The endpoint part.} Let $a_f$ be the multiplicative function supported on squarefree products of regular split
primes with $a_f(p)=2p/(p-4)$. Its Dirichlet series factors as $\zeta(s)L(s,\chi)E_f(s)$, with $E_f$
absolutely convergent for $\Re s>\tfrac12$ [P, Lemma~2.2(a)]. The local factor of $E_f$ is
$(1+a_f(p)p^{-s})(1-p^{-s})^2$ at a regular split prime, $1-p^{-2s}$ at a regular inert prime, and
$(1-p^{-s})(1-\chi(p)p^{-s})$ at $p\in\Sc$. By [P, Lemma~2.6 and Lemma~2.2(c),(d)], $C_{\mathrm{diag}}$ is
$-\frac12G_{\mathrm{reg}}P_f(0)$ times the constant term at $s=1$ of $\zeta LE_f$, and
$G_{\mathrm{reg}}P_f(0)\,L(1,\chi)E_f(1)=1/\Cf$; here
$G_{\mathrm{reg}}=\prod_{p\ \mathrm{regular\ split}}p(p-4)/(p-2)^2$. Hence
\[
C_{\mathrm{diag}}=-\frac1{2\Cf}\Bigl[\gamma+\frac{L'}{L}(1,\chi)+\frac{E_f'}{E_f}(1)\Bigr].
\]
The logarithmic derivatives of the local factors at $s=1$ are $-2\log p/((p-1)(p-2))$ at a split prime,
$2\log p/(p^2-1)$ at an inert prime, and $\log p/(p-1)+\chi(p)\log p/(p-\chi(p))$ at $p\in\Sc$. The
split part of $C_{\mathrm{diag}}$ is therefore $+\Cf^{-1}\sum_p\log p/((p-1)(p-2))$, which is exactly
$-\sum_kC_{\mathrm{off}}(k)$.

\emph{The oscillatory part.} By [P, Proposition~9.1],
$C_{R_0}=\frac12+G_{\mathrm{reg}}\sum_rc_r\int_1^\infty\Psi_r(u)u^{-2}du-1/(2P_f(0)\Cf)$, with
$c_r=C_{\mathcal A}(1+\chi(r))/\varphi(Q_f)$ [P, (3.7)] and $G_{\mathrm{reg}}C_{\mathcal A}=1/(P_f(0)\Cf)$.
This gives the first two terms. Granted Theorem~\ref{thm:main}, independence of $\Sc$ and $Q_f$ holds because $C^\star_f$ is then the limit of a quantity defined without them; we have also checked it numerically for $t^2+1$ and $t^2-2$ with several choices of $\Sc$.
\end{proof}

Each fixed modulus contributes a constant [P, Theorem~1]; summed over $k$, these constants return exactly
what the Euler product of the diagonal took from the regular split primes. For
$f=t^2+1$, with $\Sc=\{2,3\}$ and $Q_f=12$, one finds $P_f(0)=2$ and
$\Psi_r(u)=2\{u/2\}(1-\{u/2\})$ for every reduced residue $r$ modulo $12$ (only $r=1,5$ have $\chi(r)=1$), and
\[
C^\star_{t^2+1}=\frac12+\frac1{2\Cf}\Bigl[I-\frac12-\gamma-\frac{L'}{L}(1,\chi_{-4})-\log2-\frac{\log3}4
-\sum_{\substack{p\equiv3\,(4)\\p\ge7}}\frac{2\log p}{p^2-1}\Bigr],
\]
where $I=\int_1^\infty2\{\frac u2\}(1-\{\frac u2\})\,u^{-2}\,du$,
and numerically $I=0.3552701\ldots$, $\Cf=1.3728135\ldots$, $C^\star=-0.271472$, $A_f=-0.51162$. Here $I=\tfrac32-\log\pi$ and
$\frac{L'}{L}(1,\chi_{-4})=\gamma+2\log2+3\log\pi-4\log\Gamma(\tfrac14)$, so the bracket equals
\[
1-2\gamma-3\log2-4\log\pi+4\log\Gamma(\tfrac14)-\tfrac14\log3-\sum_{\substack{p\equiv3\,(4)\\p\ge7}}\frac{2\log p}{p^2-1},
\]
to be compared with the constant $\tfrac12(2-\gamma-\log2\pi)$ of the case $f(t)=t$.

\paragraph{Comparison with direct computation.} The left side of \eqref{eq:conj} can be computed in floating point for $H$ up to $10^{7.5}$ by sieving the divisor expansion of $S_f$ [P, Lemma~2.3]. Table~\ref{tab:num} compares
$W_f(H)+\log H/(2\Cf)$ with $C^\star_f$. The constant was computed by the three separate
terms of [P, (11.1)] and by Proposition~\ref{prop:constant}; the two computations share $C_{R_0}$, $\Cf$,
$L'/L(1,\chi)$ and the special and inert parts of the diagonal constant, and differ only in the
treatment of the regular split primes, so their agreement to all digits shown tests the algebra of Proposition~\ref{prop:constant}, not the value of the constant by a second route. One
point of care: the product defining $\Cf$ converges too slowly to be used directly (its partial products
over $p\le10^8$ are still wrong in the sixth digit). We compute $\Cf$ as
$1/(G_{\mathrm{reg}}P_f(0)L(1,\chi)E_f(1))$ [P, Lemma~2.2(d)]: $G_{\mathrm{reg}}$ and $E_f(1)$ are
absolutely convergent Euler products (truncated at $p\le10^8$, with an analytic estimate of the tail), $P_f(0)$ is a finite product, and
$L(1,\chi)$ and $L'(1,\chi)$ are evaluated in closed form from the digamma function and the first
Stieltjes constants of the Hurwitz zeta function at the points $a/|D_0|$.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lrrrrc@{}}
\toprule
$f$ & $\Delta$ & $\Cf$ & $C^\star_f$ & $A_f$ & observed range\\
\midrule
$t^2+1$ & $-4$ & $1.37281$ & $-0.271472$ & $-0.51162$ & $[-0.27205,\,-0.26898]$\\
$t^2-2$ & $8$ & $1.85005$ & $-0.197693$ & $-0.67664$ & $[-0.19728,\,-0.19636]$\\
$2t^2+2t+1$ & $-4$ & $2.74563$ & $-0.011964$ & $-0.09019$ & $[-0.01223,\,-0.01072]$\\
$t^2-6t+24$ & $-60$ & $1.26702$ & $-0.304084$ & $-0.48816$ & $[-0.30458,\,-0.30299]$\\
$t^2+t+11$ & $-43$ & $3.25944$ & $0.091635$ & $0.97353$ & $[0.09142,\,0.09199]$\\
\bottomrule
\end{tabular}
\caption{The constant against the data. The last column is the range of
$W_f(H)+\log H/(2\Cf)$ over $H=\lfloor 10^x+1/2\rfloor$, $x\in\{5.3,5.4,\dots,6.3\}$. Euler products over $p\le10^8$.}
\label{tab:num}
\end{table}

These are data, with no verdict: we have no error budget for the approach to the limit, and
Theorem~\ref{thm:main} gives none at these $H$. The quantity $W_f(H)+\log H/(2\Cf)$ oscillates, with
amplitude about $10^{-3}$ near $H=10^6$. For four of the polynomials $C^\star_f$ lies within the range of
the eleven sampled values; for $t^2-2$, the only positive discriminant in the table, it lies
$4\cdot10^{-4}$ below it, and the values at $H=10^7$ and $H=10^{7.5}$ are $-0.19726$ and $-0.19749$, against
$C^\star_f=-0.19769$. Finally, no data
can see the remainder of Theorem~\ref{thm:main}: at every computable $H$, $(\log\log H)^{-A}$ is
indistinguishable from a constant.

\section{How the proof goes}\label{sec:proof}

\subsection{An exact decomposition}
At a regular split prime $p$, the factor of $S_f(h)/\Cf^2$ is $G_p(1+\frac2{p-4})$ if $p\mid h$,
$G_p(1+\frac1{p-4})$ if $p\mid a^2h^2-\Delta$ and $p\nmid h$, and $G_p=p(p-4)/(p-2)^2$ otherwise.
At a regular inert prime it is $1$. The two cases have a transparent meaning. If $p\mid h$, then $t+h\equiv t$, and both roots
$t$ of $f$ modulo $p$ are common zeros of $f(t)$ and $f(t+h)$. If $p\mid a^2h^2-\Delta$ and
$p\nmid h$, there is exactly one such $t$: the two distinct roots differ by $h$. Expanding the product therefore gives a sum over pairs $(m,k)$ of coprime
squarefree products of regular split primes, with $m\mid h$ and $k\mid a^2h^2-\Delta$. The Ces\`aro weight of a
condition modulo $q=mkQ_f$ is computed exactly by a triangular Fourier identity, a finite sum of
$\Bb$-differences [P, Lemma~2.4]. The outcome [P, Proposition~2.5] is the exact identity
\[
W_f(H)=D_f(H)+E_{\mathrm{off}}(H)+R_0(H).
\]
The moduli with $k=1$ give two terms. $D_f$ is their endpoint part (the term $-h(0)/2$ of the
triangular identity); it equals $-\log H/(2\Cf)+C_{\mathrm{diag}}+O(H^{-1/4})$, through the Dirichlet
series $\zeta(s)L(s,\chi)E_f(s)$. $R_0$ is their oscillatory part together with the tail $m\ge H$; it
tends to a constant $C_{R_0}$ that depends on the special primes. $E_{\mathrm{off}}$ is a
double series over $(m,k)$, $k>1$, of oscillatory terms of the shape
\begin{equation}\label{eq:osc}
\frac{mkQ_f}{4\pi^2H}\sum_{j\ne0}\frac{1-\e(-jH/(mkQ_f))}{j^2}\sum_{\nu^2a^2\equiv\Delta\ (k)}\e_k\bigl(j\nu\,\overline{mQ_f}\bigr)\,(\dots),
\end{equation}
the dots standing for the factor $\widehat P(j\,\overline{mk})$, where
$\widehat P(t)=\sum_{s\bmod Q_f}P(s)\,\e_{Q_f}(-ts)$; it depends only on $j$ and on $mk$
modulo $Q_f$. It is the analogue, in
these coordinates, of the exact identity of [Re1, Theorem~8]. The variable $m$ plays the role of the
dilation $u$ of [Re3]: it is the part of the modulus on which the two roots agree. This is a
correspondence of scales, not of individual summands.

For each fixed $k$ the sum over $m$ converges to the constant $C_{\mathrm{off}}(k)$ with a power saving
[P, Theorem~1]. All the difficulty lies in moduli $k$ that grow with $H$.

\subsection{Two exponents}
Cut $m$ and $k$ into dyadic blocks $m\sim M$, $k\sim K$, and put
\[
\Lambda=\frac{MK}H,\qquad \theta=\frac{\log M}{\log K},\qquad L=\log 2H.
\]
Blocks with $\Lambda<L^{-20}$ are small termwise. Blocks with $\Lambda>L^{20}$ are
controlled by a bound of Nair--Tenenbaum type for weighted divisor sums of $h$ and of $a^2h^2-\Delta$
[P, Proposition~4.2; NT]. What is left is the central band $\Lambda\approx1$, a one-parameter family
indexed by $\theta$. In the language of [Re3, Re5], a block with $M\approx u$ and $K\approx H/u$ is the
part of the piece of dilation $u$ where the moduli are comparable to the length; so
$u=H^{\theta/(1+\theta)}$, and $\theta=\tfrac12$ is $u=H^{1/3}$, $\theta=1$ is $u=H^{1/2}$.

For a central block the sum \eqref{eq:osc} over $m$ is, after separating variables, a sum of Kloosterman
fractions $\e_k(c\,\bar m)$ of length $K^\theta$ to a modulus of size $K$ (for bilinear forms in such
fractions in general see [DFI97, BC]; they are not used in [P]). This is the \emph{$M$-route}
of [P]. It works from the top down:
\begin{center}\footnotesize
\begin{tabular}{@{}llll@{}}
\toprule
$\theta$ & dilation $u$ & method & reference \\
\midrule
$\theta>1+\tau_0$ & $u>H^{1/2+o(1)}$ & completion and Weil & [P, Lemma~5.9] \\
$|\theta-1|\le\tau_0$ & $u=H^{1/2+o(1)}$ & fourth moment & [P, \S7.4; FS, HB] \\
$\tfrac12+\gamma_H<\theta<1-\tau_0$ & $H^{1/3}<u<H^{1/2}$ & Bourgain--Garaev & [P, Lemma~7.2; BG] \\
$\theta\le\tfrac12+\gamma_H$ & $u\le H^{1/3+o(1)}$ & the row route & [P, \S6] \\
\bottomrule
\end{tabular}
\end{center}
Here $\tau_0,\gamma_H\to0$ slowly with $H$. In the first row one of the two variables is longer than
$\sqrt k$, so the sum can be completed. The row route also handles the narrow windows around
$\theta=\tfrac12+\frac1{2\ell}$ where the cell structure of the bilinear bound degenerates [P, \S7.2--7.3].
In [Re3, Re5] power savings were obtained for $u>H^{0.47}$ (the first two rows and the upper part of the
third) and, for $\Delta<0$, for $u\le H^{1/3-c}$ (part of the fourth). The rest, and for $\Delta>0$
everything below $H^{0.47}$, was open. Below $\theta=\frac12$ the $M$-route stops. The sum is then
shorter than the square root of its modulus, and for such short sums (of length at least $k^{c}$) the best bound
we know saves a factor $(\log k)^{1/2}$, up to powers of $\log\log k$ [BG, Theorem~5], far less than
is needed here.

\subsection{The row route}
The roots $\nu$ of $a^2\nu^2\equiv\Delta\pmod k$ correspond, by Gauss, to the primitive representations
$k=Q_h(x,y)$ by a fixed set of forms of discriminant $\Delta$ [P, Lemma~6.1]. Treating sums over the
roots of a quadratic congruence through binary forms and sums of Kloosterman type goes back to Hooley
[Ho, Ho2]; see [DFI95, DFI12] for irreducible and [DM] for reducible quadratics. For $\Delta>0$ the forms have infinitely many automorphs, and the representations are counted in a fundamental sector for the fundamental unit; this changes the region over which $(x,y)$ runs and not the estimates for a row [P, \S10]. Write $X=\sqrt K$; then
$|x|,|y|\ll X$. Fix the longer coordinate, say $x$, and the dilation $m$. Then additive reciprocity turns the root phase into
\[
\e_k\bigl(j\nu\,\overline{mQ_f}\bigr)=\e\Bigl(\frac{j\varepsilon\mathcal L(y)}{Nk}\Bigr)\cdot
\e_N\Bigl(-j\varepsilon\,\mathcal L(y)\,\overline{Q_h(x,y)}\Bigr),\qquad N=Q_f\,a\,m\,|x|,\quad
\varepsilon=\mathrm{sgn}(x),
\]
with $\mathcal L(y)=B_hx+2C_hy$, when $x$ and $C_h$ have no common prime factor; the first
factor varies slowly with $y$. In general put $g_x=\mathrm{rad}\gcd(x,C_h)$, $R=Q_fam$ and $k'=k/g_x$,
so that $(k',Ng_x)=1$: the last factor becomes
$\e_N\bigl(-j\varepsilon(\mathcal L(y)/g_x)\,\overline{k'}\bigr)$, times
$\Xi_x(y)=\e_{g_x}\bigl(-jB_h\overline{Rk'}\bigr)$, which for a fixed row and frequency depends only on
$y\bmod g_x$. In the rows where $y$ is the longer coordinate the phase is that of the transposed form at
frequency $-j$, while the Bernoulli factor is unchanged [P, Lemmas~6.2 and~6.4]. For fixed $(m,x)$ this is a \emph{row}: a sum over $y$ of
length about $X$ of a rational function of $y$ modulo $N\approx MX$. This is the dual formulation of the
same sum. The variable that ran over the roots now runs over a line of lattice points, and the modulus
has moved from $k$ to $mx$.

Compare the two at $\theta=\tfrac12$, that is, $M\approx\sqrt K$:
\begin{itemize}
\item the $M$-route has length $K^{1/2}$ for modulus $K$;
\item the row has length $X=K^{1/2}$ for modulus $N\approx MX\approx K$.
\end{itemize}
Both are \emph{exactly} at the square-root barrier. Completion gives a nontrivial bound for a row
only when $N$ is smaller than $X^2$ by a power of $L$, that is for $\theta\le\tfrac12-O(\log L/L)$, and
the $M$-route needs $\theta>\tfrac12+\gamma_H$. The two meet
at the band that resisted.

The difference is in the moduli. The modulus $k$ of the $M$-route is a single variable. It may be
prime, and in any case its factorisation is not under our control. The modulus $N=Q_fa\,m\,|x|$ of the
row is a product of two independent variables, and the argument uses an \emph{admissible} divisor of it.
Put $B_{\rm bad}=6Q_fa|\Delta|\prod_h|A_hC_h|$ and
$P_{\rm sat}(N)=\prod_{p^\nu\Vert N,\ \nu\ge2\ {\rm or}\ p\mid B_{\rm bad}}p^\nu$. An admissible divisor
$q_1\mid N$ satisfies $P_{\rm sat}\mid q_1$, with $q_1/P_{\rm sat}$ squarefree and coprime to $N/q_1$,
and lies in the window $[c_1MX^{-1}L^{124},c_2XL^{-124}]$, with $c_1,c_2$ depending on $f$ [P, \S6.3];
then $q_2=N/q_1$ is squarefree and coprime to $q_1$ and to $B_{\rm bad}$. In the ranges of $\theta$ where
the row route is used, the rows without one carry little weight (\S3.4), and for the others the
$q$-analogue of van der Corput's method [HB2, GR] applies. Its use for incomplete sums of Kloosterman type to a modulus with a prescribed
factorisation is standard [Ir, WX]; the closest published statement we know is Lemma~8 of Dartyge and
Martin [DM], which, like [P, Lemmas~6.13--6.16], replaces the usual factor $N^\varepsilon$ by explicit powers of
$\log$ and of $3^{\omega(q_1)}$. Neither [WX] nor [DM] can be quoted here: the bounds of [WX] carry a factor $N^\varepsilon$, more than the whole saving available, and [DM, Lemma~8] is for the phase $\e_q(\alpha\bar n)$, whereas the phase of a row is of that type only at the primes dividing $x$ and is a sum of two shifted inverses at the primes dividing $m$. [P] therefore proves the one-step bound it needs directly [P, Lemma~6.16]. Shifting $y$ by multiples of $q_1$ removes the $q_1$-part of the phase. What remains are
complete sums modulo $q_2=N/q_1$ of a rational function of degree at most $(2,4)$. The Weil bound, in the
form of Moreno--Moreno [MM], controls these sums once one checks that the function is not of the form
$\phi^p-\phi$; it has simple poles. For a row the estimate [P, Proposition~6.9] has two terms: a main
term $XL^{-30}\tau(N)^2(N,j)^{1/4}$ and a term from large square divisors of $Q_h(x,y)$, both multiplied
by the endpoint value plus the variation of the slowly varying amplitude; averaged over rows the
divisor factors and the large squares are controlled [P, Proposition~6.19]; summed over the rows, the frequencies $j$ and the central blocks, the total is $O(L^{-1})$ [P, Corollary~6.20]. The rows are then summed, after the arithmetic weights attached to $k=Q_h(x,y)$ have been written as divisor sums of bounded level [P, \S6.4--6.7].

In [Re5] the moving moduli were treated with the modulus $k$ itself, by bilinear bounds for
Kloosterman fractions; at the exceptional sizes $N\approx k^{1/4}$ this requires a bound for the six-fold
additive energy of reciprocals that is not available [Re5, \S6]. Reciprocity moves the arithmetic to a
modulus whose factorisation is controlled.

\subsection{Where the remainder comes from}
A row is \emph{saturated} if $P_{\rm sat}(N)>C^{\rm sat}_fL^{12}$, \emph{good} if it is not saturated and
$N$ has an admissible divisor, and \emph{bad} otherwise; saturated rows are bounded separately, and bad
rows trivially [P, \S6.3]. For $\theta\le\tfrac12-C\log L/L$ every non-saturated row is good. Just above
$\tfrac12$ the window narrows. A bad row needs both $m$ and $|x|$ to have no divisor in the reduced window
$[A_w,B'_w]$, $A_w=c_1MX^{-1}L^{124}$, $B'_w=c_2XL^{-124}/(C^{\rm sat}_fL^{12})$ [P, Lemma~6.23(a)], so a
block's bad rows weigh at most $\min(\Lambda,1)$ times the product of two normalised masses: the
$a_f$-weighted mass of such $m$, divided by $M$, is $\ll(\theta-\frac12)^++\log L/L$, and the number of
such $x$, divided by $X$, is $\ll\log L/L$ [P, Lemma~6.23(b1),(b2),(d)]. The row route is used up to
$\theta=\frac12+\gamma_H$, and summed over that range the bad rows cost
$\ll(\log L)^2\gamma_H^2$ [P, Proposition~6.24]. With the choice $\gamma_H=(\log L)^{-1-\varepsilon_0}$
made in [P] this is $(\log\log H)^{-2\varepsilon_0}$, which gives the remainder of Theorem~\ref{thm:main}.

\section{Remarks and open problems}

\begin{enumerate}
\item \emph{The rate.} The remainder is decided by two things: how close to $\theta=\tfrac12$ the
bilinear bound can take over, and how many rows are bad. [P] fixes $\gamma_H=(\log L)^{-1-\varepsilon_0}$
and checks it against twenty-eight listed constraints (one of them superseded) [P, \S11.2]. We have not settled whether a
negative power of $L$ is admissible there. If it were, the remainder would become $(\log H)^{-c}$.
\item \emph{A power saving} would need a nontrivial bound for the bad rows. Their long coordinates have
a rigid shape, $|x|=s\,t$ with $s$ small and $t$ a prime or a product of two large primes
[P, Lemma~6.21, \S7.3], which suggests a bilinear treatment in $(m,t)$. We have not pursued it.
\item \emph{Effectivity.} The argument of [P] is effective in principle, for fixed computable auxiliary
choices and effective constants in the cited estimates, but no threshold has been computed; one constraint
alone already forces $\log H\ge 10^{30}$ for illustrative parameters. The constant itself is computable to any precision from Proposition~\ref{prop:constant}.
\item \emph{Other polynomials.} The row route rests on the Gauss correspondence between roots of a
quadratic congruence and representations by binary forms. We know no substitute in degree $\ge3$.
Integer-valued quadratics outside $\Z[t]$ should reduce to the present case by a substitution, but the
local factors at $2$ must be tracked.
\item \emph{What is not affected.} The spectral description of the dilated pieces in [Re4] and the role of
Dedekind zeta zeros in the second moment [Re2] are independent of the present result. For $f(t)=t$ the
corresponding role of the zeros of $\zeta$ is the subject of [GSu1, GSu2].
\item \emph{Related recent preprints.} Unrefereed preprints of November--December 2026 concern
neighbouring questions: [Me] treats the reducible case $t(t+2)$ (see the introduction); [Ri, \S6.2] proposes heuristically a variance law for primes of the form $n^2+1$ in short
intervals with a numerically fitted second-order constant, and [MSz] treats the singular series of
\emph{linear} pairs at quadratic shifts, in an average over a family of polynomials; it does not concern
$S_f$ for a fixed $f$. [Ri, \S6.2] does concern the fixed polynomial $n^2+1$, but heuristically and at the
level of prime counts: no asymptotic for sums of $S_f$ is stated there.
Farland [Fa] extends Merdy's method to $t(t+k)$ for every even $k>0$ and to unequal gaps,
and Chen [Ch] studies pair corrections for averages of the singular series of growing families
of translated finite sets; both concern linear patterns, not a fixed irreducible quadratic.
\end{enumerate}

\section*{Acknowledgements and disclosure}\label{sec:status}

Both authors worked with large language models (Anthropic Claude, OpenAI ChatGPT) for drafting,
derivation, checking and computation, and take responsibility for the content. The proof in [P] has been
checked with this assistance but not yet by a human specialist, and we would welcome such a reading.

\paragraph{Formal verification.} {\sloppy We state what is machine-checked, under which assumptions, and what
is not.

\emph{Theorem~\ref{thm:main}.} In the normalisation of [P], that is
$W_f(H)=-\log H/(2\Cf)+C^\star_f+O_{f,A}((\log\log H)^{-A})$ for integers $H\ge16$, it is a theorem of the
first author's Lean~4/Mathlib development (MASTER\_LEAN, Rev.~217, the companion formalisation of
[P] Rev.~213; theorems \texttt{g10\_Theorem2}, \texttt{g10\_Theorem2\_corollary}). The formal theorem
is conditional on four explicit premises, which are restricted forms of [NT, Corollary~3], [MM, Theorem~2],
[BG, Theorem~3] and [FS, Lemma~2.2]; they are hypotheses of the theorem, not proved in Lean. It uses only
the standard axioms \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}. The development was
rebuilt from source (using the official Mathlib cache), with network isolation and a fresh kernel re-check (\texttt{leanchecker -{}-fresh}), in a separate Linux environment on the first author's machine on 2 December 2026, and rebuilt
again on a different machine by the second author on 4 December 2026, where the same proof-term graph,
the same axioms and a fresh kernel re-check were reproduced on 11 December 2026; the logs are available
from the authors. A rebuild re-checks the proofs, not the
statements. The constant in the formal theorem is the Lean term
\texttt{g10\_pf\_Cstar}, which is (11.1a) of [P]: $C_{\mathrm{diag}}+C_{R_0}$ plus the explicit sum over
regular split primes; that this sum is the sum of the limits $C_{\mathrm{off}}(k)$ of the fixed-modulus
terms is a separate, unconditional theorem of the same development (\texttt{g10\_Ek\_tendsto\_canonical}).

\emph{Proposition~\ref{prop:constant}} is machine-checked with no premises, as an identity for
\texttt{g10\_pf\_Cstar} (theorem \texttt{g10\_Proposition2\_If}, in one file built on MASTER\_LEAN). The check
covers the factorisation $\zeta L E_f$ for $\mathrm{Re}\,s>1$, the constant term at $s=1$ and the local
logarithmic derivatives of $E_f$.

\emph{The two normalisations.} The identity
$S_f(h)=\Cf^2\prod_p p(p-2\omega(p)+\nu_p(h))/(p-\omega(p))^2$ ($h\ne0$) is machine-checked separately, for
the objects of [Re1], assuming that the product defining $\Cf$ converges in increasing order of $p$; the
product on the right converges absolutely. The expansion and the summed identity of [Re1, Theorem~3] (its equations (8) and (9)) and the exact identity behind its Theorem~8 (numbered Theorem~1 and Theorem~5 in the Lean sources, which follow an earlier numbering; the identity was corrected by a missing term during formalisation, and the paper now prints the corrected form) are verified in Lean under the same assumption. Nothing formal links the Lean objects of [Re1] with those
of MASTER\_LEAN; that they are the same functions is a comparison of definitions on paper.

\emph{Not machine-checked.} (i) The four premises themselves. Each has been compared with its
printed journal source by model readers, not by a specialist: the premise for [NT] is Corollary~3 there
(p.~126) for two fixed polynomials; that for [MM] is a special case of Theorem~2 there (p.~524); that
for [BG] is Theorem~3 there (p.~44) restricted to $3\le N_1,N_2<m$, the range in which its printed
proof, through [BG, Theorem~1] and a lemma of Karatsuba [Ka, p.~972], applies; that for [FS] is
Lemma~2.2 there (p.~294) at $\varepsilon=1/16$ for integer $K$, whose proof refers to Heath-Brown's
argument [HB, pp.~367--368], which extends to every modulus and every $1\le K\le q$.
(ii) The independence of $\Sc$ and $Q_f$ as an unconditional statement: formally it is the first
conjunct of the conditional theorem. (iii) Every numerical value. \emph{Who checked the statements:}
that the formal statements say what the printed ones say has been checked by the authors with AI
assistance only (separate model readers, whose reports are with the authors), not by a specialist. [P]
itself notes that some auxiliary correspondences in its formalisation dossier are established by
documentary attestation rather than by identity of proof terms; this concerns which formal declarations
correspond to which steps of [P], not the formal statement of Theorem~\ref{thm:main}, which the kernel
checks given the four premises.\par}

The numbers in Section~\ref{sec:constant} are produced by scripts in the authors' shared repository.
The scripts, logs and Lean sources are available from the authors on request, and will be made
available to referees.

\end{document}